\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=26mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\definecolor{ink}{RGB}{25,67,92}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink]{hyperref}
\hypersetup{pdftitle={Weak congruences of real partial operations with discontinuous base dependence},pdfauthor={Etsuo Kato},pdfkeywords={Partial algebras, weak congruences, strong congruences, fixed points, quantifier elimination}}
\usepackage{microtype}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{example}[theorem]{Example}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} Weak congruences of real partial operations\\[3pt]
with discontinuous base dependence\par}
\medskip
{\large Etsuo Kato}\par
4 January 2027
\end{center}
\begin{abstract}
We ask when every nonidentity weak congruence of a real partial operation identifies all admissible bases $b>\lambda>1$. The height functions are continuous and strictly increasing, with $K_b(0+)=1$ and $K_b(1)=b$. If every fixed-height function is continuous on a common tail, iteration on base equivalences constructs the least nonidentity weak congruence. A single jump can force the iteration to take $\omega$ stages. For a partition by finitely many cuts, a sign test determines which cuts to delete at each update. Suppose the fixed-height functions are continuous off $n\ge1$ cuts and the height functions for bases in the last open cell share no uniform initial interval of agreement. The sharp bounds are then $n$ strict updates from the cell partition and $n+1$ from the relation identifying only the last open cell. For semialgebraic data over the real algebraic numbers under these hypotheses, we decide whether all bases must be identified and whether equality is the only strong congruence.
\end{abstract}

\section{The question}\label{sec:1}

Fix $\lambda>1$ and write
\[
X=(0,\infty),\qquad B=(\lambda,\infty),\qquad J=(1,\infty).
\]
Let $K:B\times X\to X$. For every $b\in B$ assume that $K_b(t)=K(b,t)$ is continuous and strictly increasing, with $K_b(0+)=1$ and $K_b(1)=b$. Thus $K_b(X)\subset J$ and $K_b(J)\subset B$. The extension $K_b(0)=1$ is only an auxiliary convention.

We specialize Kracht's terminology \cite{Kracht} to $K$. Here \emph{weak} relaxes preservation of definedness. Reflexivity on all of $X$ is required throughout, even at points outside the set of admissible bases. An equivalence $E$ on $X$ is a \textbf{weak congruence} if
\[
a\,E\,b,\quad a,b\in B,\quad x\,E\,y
\quad\Longrightarrow\quad K_a(x)\,E\,K_b(y).
\]
It is \textbf{strong} if in addition $x\,E\,y$ implies $(x\in B\Leftrightarrow y\in B)$, since the domain is $B\times X$. Write $\Delta_S$ for equality on $S$. The question in Section~6 of \cite{Kato} concerns the following assertion for every weak congruence $E$.
\begin{equation}\label{eq:1}
E\ne\Delta_X\quad\Longrightarrow\quad B^2\subseteq E.
\end{equation}
Theorem~2.1(a) of \cite{Kato} proves \eqref{eq:1} when every fixed-height function of the base is continuous. Example~3.4 there shows that a jump can obstruct it. In Burmeister's terminology, our weak congruences are congruence relations \cite[p. 16]{Burmeister} and our strong congruences are closed congruences \cite[p. 19, definition preceding Proposition~1.15]{Burmeister}.

Section~\ref{sec:2} locates the obstruction at the lower endpoint of an identified ray. Section~\ref{sec:3} gives a sufficient condition for identification within continuity intervals. Section~\ref{sec:4} uses ordinary equivalence generation to reduce compatibility in both arguments to a fixed point problem on the bases alone. A continuous tail supplies the starting relation. With the separation hypothesis of Section~\ref{sec:3}, one update from the last open cell already identifies the bases within each cell. Lemma~\ref{lemma:4.3} tracks the exceptional bases that still separate classes. Corollary~\ref{corollary:4.4} gives the finite bounds, and Theorem~\ref{theorem:5.2} proves sharpness. Without separation, Theorem~\ref{theorem:5.1} shows that all finite stages can be needed.

\section{How an identified ray can stop}\label{sec:2}

For $p>\lambda$ and $b>p$ there is a unique $h_p(b)\in(0,1)$ with $K_b(h_p(b))=p$. Call $p$ a \textbf{common level} if $h_p$ is constant on $(p,\infty)$. Equivalently, there is no triple $d,e>p$, $0<t<1$ with
\begin{equation}\label{eq:2}
K_d(t)<p<K_e(t).
\end{equation}
Indeed, two different inverse heights allow a height strictly between them.

\begin{lemma}\label{lemma:2.1}
Suppose an $E$-class $L$ of a weak congruence contains a right ray $(r,\infty)$. Set
\[
m=\inf\{r\ge\lambda:(r,\infty)\subseteq L\}.
\]
Then $(m,\infty)\subseteq L$. If $m>\lambda$, it is a common level.

\end{lemma}
\begin{proof}
For each $x>m$, some $r<x$ belongs to the defining set. Assume $m>\lambda$. If \eqref{eq:2} holds at $p=m$, then $d,e\in L$. Vary the height from $t$ to $h_m(d)$. The output at $e$ stays above $m$, and the output at $d$ fills $[K_d(t),m]$. Weak compatibility puts the entire interval in $L$. Thus $\max\{\lambda,K_d(t)\}<m$ belongs to the defining set, a contradiction. This uses continuity only in height.
\end{proof}

\begin{theorem}\label{theorem:2.2}
Assume that for some $M>\lambda$ the functions $b\mapsto K_b(t)$ are continuous on $(M,\infty)$ for every $t>0$. If no $p\in(\lambda,M]$ is a common level, \eqref{eq:1} holds. In particular it holds if, for each $0<t<1$, the function $b\mapsto K_b(t)$ is right continuous at every point of $(\lambda,M]$.

\end{theorem}
\begin{proof}
Restrict the admissible bases to $(M,\infty)$ while keeping $X$ as carrier and retaining every height. Every nonidentity weak congruence remains a nonidentity weak congruence. With $M$ in place of $\lambda$ the hypotheses are preserved, since $K_b(J)\subset(b,\infty)\subset(M,\infty)$ for $b>M$. The continuous classification \cite[Theorem~2.1(a)]{Kato} places $(M,\infty)$ in one class. For that class Lemma~\ref{lemma:2.1} gives $m\le M$. If $m>\lambda$, then $m\in(\lambda,M]$ is a forbidden common level. Hence $m=\lambda$. For the last assertion fix $e>p$. Choose $t<1$ close enough to one that $K_e(t)>p$. Since $K_p(t)<p$, right continuity supplies $d>p$ giving \eqref{eq:2}.
\end{proof}

The common-level condition alone does not characterize failure. It controls the base position. Reuse of a point as a height may remove the obstruction.

\begin{example}\label{example:2.3}
Let $\lambda=2$ and define
\[
K_b(t)=
\begin{cases}
1+(b-1)t,&2<b\le3,\ 0<t\le1,\\
b+(t-1)/4,&2<b\le3,\ t>1,\\
1+4t,&b>3,\ 0<t\le1/2,\\
3+(2t-1)(b-3),&b>3,\ t>1/2.
\end{cases}
\]
The branches match at their endpoints and satisfy the height assumptions. Here $h_3(b)=1/2$ for all $b>3$. As in Theorem~\ref{theorem:2.2}, every nonidentity weak congruence has a class $L$ containing $(3,\infty)$. Applying $K_{9/4}$ to these equivalent heights puts the image $K_{9/4}((3,\infty))=(11/4,\infty)$ in a single class. The image meets $L$, so $(11/4,\infty)\subseteq L$. Now $m\le11/4$, and right continuity gives \eqref{eq:2} at every $p\in(2,11/4]$. Lemma~\ref{lemma:2.1} forces $m=2$, proving \eqref{eq:1}.
\end{example}

\section{Identification within continuity intervals}\label{sec:3}

Assume now that $D\subset B$ has $n<\infty$ points and that every fixed-height function is continuous on each component of $B\setminus D$. Our $2n+1$ cells are these open components and the singletons of $D$. No endpoint matching is required.

Write $T$ for the last open cell, taking $T=B$ if $D$ is empty. We assume
\begin{equation}\label{eq:3}
\forall\varepsilon>0\quad\exists a,b\in T\quad\exists t\in(0,\varepsilon]
\qquad K_a(t)\ne K_b(t).
\end{equation}
Thus there is no initial interval of positive length on which all sections in $T$ agree. One pair in $T$ with different right germs at zero suffices. The pair in \eqref{eq:3} may also vary with $\varepsilon$.

For instance, with $\lambda=2$ and $T=B$, join $(0,1)$, $(1/b,1+1/b)$ and $(1,b)$ by line segments and continue the second segment beyond height $1$. Every pair agrees near zero, yet \eqref{eq:3} holds because $1/b$ tends to zero and the second slope exceeds $1$. At each fixed height the two formulas agree at the moving join, so the fixed-height function is continuous.

\begin{lemma}\label{lemma:3.1}
Under \eqref{eq:3}, every nonidentity weak congruence contains the square of each cell.

\end{lemma}
\begin{proof}
Let $E$ be a nonidentity weak congruence. Restrict the operation to $T\times X$, retaining the full carrier $X$. As in Theorem~\ref{theorem:2.2}, $E$ remains nonidentity, so \cite[Theorem~2.1(a)]{Kato} gives $T^2\subseteq E$. Fix $z$ in any open cell and $d_0<z$ in the same cell. Choose $1<\eta<\lambda$ so close to $1$ that $K_{d_0}(\eta)<z$. We claim that some $a,b\in T$ and $h>0$ satisfy
\[
1<K_a(h)<K_b(h)<\eta.
\]
Each $c\in T$ reaches $\eta$ at a unique height $s_c\in(0,1)$. If two heights differ, label them so that $s_a>s_b$. Then the strict inequality $K_a(s_b)<K_b(s_b)$ persists just to the left of $s_b$. Choosing $h$ there gives $K_b(h)<K_b(s_b)=\eta$ by strict increase. If all $s_c$ coincide at $s$, apply \eqref{eq:3} with $\varepsilon=s/2$ and relabel the pair. This proves the claim in both cases.

Put
\[
U(d,t)=K_d(K_a(t)),\qquad V(d,t)=K_d(K_b(t)).
\]
On $[d_0,z]$ the outer operation is jointly continuous in base and height. Indeed, if $(d_j,x_j)\to(d,x)$ with $x>0$, then for $0<\delta<x$ and all large $j$,
\[
K_{d_j}(x-\delta)\le K_{d_j}(x_j)\le K_{d_j}(x+\delta).
\]
Take lower and upper limits using continuity at the two fixed heights, then let $\delta\downarrow0$ using continuity in height. At $t=0$ the inner functions extend continuously to 1, so $U(d,0)=V(d,0)=d$.

We have $U(d_0,h)<V(d_0,h)<z$ and $U(d,h)<V(d,h)$ throughout. Both terminal values at $d=z$ exceed $z$. For each $W\in\{U,V\}$ let $r_W$ be the last solution of $W(d,h)=z$ in $[d_0,z]$. Thus $d_0<r_W<z$ and $W(d,h)>z$ on $(r_W,z]$. On $[r_W,z]$ the equation $W(d,\tau_W(d))=z$ has a unique solution in $[0,h]$. Indeed $W(d,0)=d\le z\le W(d,h)$ and $W$ increases strictly in height. For $d_j\to d$ in this interval, every convergent subsequence of $\tau_W(d_j)$ has limit $\tau_W(d)$ by joint continuity and uniqueness. Compactness of $[0,h]$ gives continuity of $\tau_W$, with $\tau_W(r_W)=h$ and $\tau_W(z)=0$.

For $d\in[r_U,z)$, the height $\tau_U(d)$ is positive. Since $a$ and $b$ are equivalent, two applications of compatibility give $V(d,\tau_U(d))\,E\,U(d,\tau_U(d))=z$. At $d=z$ the two values equal $z$ by normalization. The continuous image of $[r_U,z]$ under $d\mapsto V(d,\tau_U(d))$ therefore lies in the class of $z$ and contains $[z,V(r_U,h)]$, with $V(r_U,h)>U(r_U,h)=z$. Interchanging $U$ and $V$ gives $[U(r_V,h),z]$ in the same class, with $U(r_V,h)<z$. The classes restricted to the cell are relatively open and the cell is connected. This localizes the last-crossing argument of \cite[Lemma~2.2]{Kato} without taking limits of equivalent pairs.
\end{proof}

Condition \eqref{eq:3} cannot simply be dropped from Lemma~\ref{lemma:3.1}. In Example~\ref{example:2.3} replace the branch for $2<b\le3$, $t>1$ by $1+(b-1)t$, as in \cite[Example~3.4]{Kato}. Take $(3,\infty)$ as one class and every remaining point as a singleton. This relation is a strong congruence. Indeed, bases above $3$ agree through height $1/2$ and give outputs above $3$ thereafter, while every base sends heights above $3$ into $(3,\infty)$. This gives weak compatibility, and the only nonsingleton class lies in $B$, so the congruence is strong. Thus $(2,3)$ need not collapse. Example~\ref{example:2.3} itself has the same common initial segment on $T$ and satisfies \eqref{eq:1}, so \eqref{eq:3} is not necessary for \eqref{eq:1}.

\section{Which partitions extend?}\label{sec:4}

Write $P$ for an equivalence on $B$. Define
\[
U_P=\{(K_a(t),K_b(t)):a\,P\,b,\ t>0\},\qquad
H_P=\operatorname{EqCl}_J(U_P).
\]
For a relation $\rho$ on $S$, $\operatorname{EqCl}_S(\rho)$ denotes the least equivalence on $S$ containing $\rho$. It uses finite chains, with no topological closure. The normalization $K_b(1)=b$ gives $P\subseteq U_P$.

\begin{theorem}\label{theorem:4.1}
Assume only $K(B\times X)\subseteq J$, $K(B\times J)\subseteq B$ and $K_b(1)=b$. Then $P$ is the restriction to $B$ of a weak congruence exactly when
\begin{equation}\label{eq:4}
H_P\cap B^2\subseteq P,\qquad
(K_d(u),K_d(v))\in P\quad ((u,v)\in U_P,\ d\in B).
\end{equation}
If so, the least extension is $H_P$ on $J$ with all remaining points singleton.

\end{theorem}
\begin{proof}
Every extension contains $U_P$ and $H_P$. Its compatibility at the height position gives the second condition because $K_d(J)\subset B$. Conversely, adjoin the indicated singletons. Since $P\subseteq U_P\subseteq H_P$, the first condition gives $H_P\cap B^2=P$. The second extends along every finite chain in $U_P$ by transitivity in $P$. Thus changing a height within one class gives equivalent outputs. Changing the base at a fixed height gives a pair in $U_P$. Changing the two positions successively proves the claim and the forced inclusion proves minimality.
\end{proof}

The first test in \eqref{eq:4} allows a chain to leave $B$ and return. For partitions defined by finitely many cuts, Lemma~\ref{lemma:4.3} below eliminates the need to search over such chains.

Define the update on equivalences on $B$ by
\begin{equation}\label{eq:5}
F(P)=\operatorname{EqCl}_B\left(
 P\cup(H_P\cap B^2)
 \cup\{(K_d(u),K_d(v)):(u,v)\in U_P,\ d\in B\}
\right).
\end{equation}
The map $F$ is monotone and contains its input. By Theorem~\ref{theorem:4.1} its fixed points are precisely the restrictions of weak congruences.

We use the standard construction of a least fixed point by increasing iteration. The features specific to this problem are that the iteration takes place entirely on $B$ and that continuity supplies a starting relation contained in every nonidentity weak congruence.

\begin{theorem}[continuous tail]\label{theorem:4.2}
Under the assumptions of Section~\ref{sec:1}, suppose that for some $M\ge\lambda$ every fixed-height function $b\mapsto K_b(t)$ is continuous on $(M,\infty)$. Put
\[
Q_0=\Delta_B\cup(M,\infty)^2,\qquad
Q_{i+1}=F(Q_i),\qquad Q_\omega=\bigcup_{i\ge0}Q_i.
\]
Then $F(Q_\omega)=Q_\omega$. The least extension of $Q_\omega$ in Theorem~\ref{theorem:4.1} is the least nonidentity weak congruence. In particular, \eqref{eq:1} holds exactly when $Q_\omega=B^2$.

\end{theorem}
\begin{proof}
As $Q_i\subseteq Q_{i+1}$, the union $Q_\omega$ is an equivalence. Indeed, any two pairs needed for transitivity occur together at the larger of their two stages. Moreover,
\[
U_{Q_\omega}=\bigcup_{i\ge0}U_{Q_i},\qquad
H_{Q_\omega}=\bigcup_{i\ge0}H_{Q_i}.
\]
The first equality follows from the single base pair witnessing each generator. For the second, a finite chain uses only finitely many generators, all present at one common stage. Consequently, if $(x,y)\in H_{Q_\omega}\cap B^2$, then $(x,y)\in H_{Q_i}\cap B^2\subseteq Q_{i+1}$ for some $i$. If $(u,v)\in U_{Q_\omega}$, choose $i$ with $(u,v)\in U_{Q_i}$. For every $d\in B$ we then have $(K_d(u),K_d(v))\in Q_{i+1}$. Thus $Q_\omega$ satisfies both tests in \eqref{eq:4}, so $F(Q_\omega)=Q_\omega$.

Every nonidentity weak congruence identifies the tail by \cite[Theorem~2.1(a)]{Kato}, applied as in Theorem~\ref{theorem:2.2}. Its restriction is a fixed point containing $Q_0$, hence contains each $Q_i$ and their union. The least extension of $Q_\omega$ is nonidentity because it identifies the tail. Every nonidentity weak congruence contains $U_{Q_\omega}$ and therefore this extension. Restricting the extension to $B$ gives the stated criterion.
\end{proof}

In particular, $Q_\omega$ is independent of the choice of $M$ because it is the restriction of the unique least nonidentity weak congruence. The finite stages may depend on $M$.

\subsection*{Updating a partition by cuts}

For finite $S\subset B$ let $C(S)$ be the equivalence on $B$ whose blocks are the components of $B\setminus S$ and the singletons of $S$. Equivalently, two points have the same sign relative to each $p\in S$, where the three signs of $x-p$ distinguish the two sides and equality. Thus $C(D)=P_0$ and $C(\varnothing)=B^2$.

\begin{lemma}[cut update]\label{lemma:4.3}
Under the height assumptions of Section~\ref{sec:1}, put $P=C(S)$. Let $S'$ be the set of all $p\in S$ such that, for every $a\,P\,b$, $t>0$ and $d\in B$, the two entries of each of the following pairs have the same sign relative to $p$:
\begin{equation}\label{eq:6}
(K_a(t),K_b(t)),\qquad
(K_d(K_a(t)),K_d(K_b(t))).
\end{equation}
Then $F(P)=C(S')$. In the first pair even outputs in $J\setminus B$ are compared with $p$.

\end{lemma}
\begin{proof}
Equality of signs persists along finite chains on $J$. Hence every pair of $H_P\cap B^2$ agrees at each retained cut. The second pair in \eqref{eq:6} handles the remaining generators in \eqref{eq:5}, so $F(P)\subseteq C(S')$.

For the converse, write $E=F(P)$. Call a cut of $S$ removed if its singleton and both adjacent open $S$-cells lie in one $E$-class. Let $A$ consist of the cuts not removed in this sense. Since $P\subseteq E$, joining the cells across the removed cuts gives $C(A)\subseteq E$. We show $A\subseteq S'$.

Fix $a\,P\,b$ and consider the two coordinates of either pair in \eqref{eq:6} as paths in the height variable. For the first pair start at $t=1$, where the values are $a,b$ in the same $C(A)$-block. Follow the paths separately towards larger and towards smaller heights. For the second pair start at $t=0$ with the common auxiliary value $d$ and move towards larger heights. In each traversal the paths are continuous and strictly monotone in the same direction. If they start on a cut of $A$, they depart into the same open interval.

Suppose the signs differ at some cut of $A$ at a positive height $t_*$. Restrict the traversal to the closed segment from its starting height to $t_*$. List only encounters with cuts in $A$, ignoring $S\setminus A$. The list is finite because each path meets each cut of $A$ at most once. A sign relative to $p\in A$ can change only at an encounter with $p$. If the two paths reach $p$ together, their signs agree there and immediately afterwards. Hence there is a first encounter with a cut of $A$ at which the paths do not reach the same cut together. Immediately before it the paths lie in the same component of $J\setminus A$. They approach the same end of that interval, so one path hits a cut $p\in A$ while the other is still strictly inside the interval. At an increasing encounter the other value is in $B$ because the paths started in $B$ and increased. At a decreasing encounter it is greater than $p>\lambda$. Thus both values lie in $B$ at and near the encounter, even for the first pair. The encounter occurs at positive height. Even if it occurs at $t_*$, the paths are defined on both sides of that height.

Throughout a sufficiently small neighborhood the other path stays in one open $C(A)$-block, hence in one $E$-class. Each pair there belongs to $E$ by \eqref{eq:5}. In the first case it belongs to $U_P\cap B^2\subseteq H_P\cap B^2$, and in the second it is a generator in the last set of \eqref{eq:5}. The crossing path therefore puts $p$ and points immediately on both sides of $p$ in that same class. As $P\subseteq E$, both adjacent open $S$-cells belong to it. This contradicts $p\in A$. Thus $A\subseteq S'$ and $C(S')\subseteq C(A)\subseteq E$, as required.
\end{proof}

\begin{corollary}[finite cells]\label{corollary:4.4}
Assume the height hypotheses of Section~\ref{sec:1} and let $D\subset B$ have $n$ points. Start with $P_0=C(D)$ and set $P_{i+1}=F(P_i)$.

(a) The iteration stabilizes after at most $n$ strict updates. Its limit $P_*$ is the restriction of the least weak congruence identifying the bases within each block of $C(D)$.

(b) Assume in addition the continuity hypotheses of Section~\ref{sec:3} and \eqref{eq:3}. Then $P_*=Q_\omega$, so \eqref{eq:1} holds exactly when no cut remains. Starting from $Q_0=\Delta_B\cup T^2$, the sequence $Q_i$ reaches $Q_\omega$ after at most $n+1$ strict updates for $n\ge1$. For $n=0$ both starting relations are $B^2$ and no update is needed.

\end{corollary}
\begin{proof}
By Lemma~\ref{lemma:4.3} every strict update deletes at least one cut and introduces none. Thus $P_n=P_*$. The restriction of any weak congruence identifying the bases within each block of $C(D)$ is a fixed point containing $P_0$, hence contains $P_*$ by monotonicity. Such a congruence contains $U_{P_*}$ and therefore the least extension of $P_*$ given by Theorem~\ref{theorem:4.1}. This proves (a).

Under the additional hypotheses, Lemma~\ref{lemma:3.1} shows that every nonidentity weak congruence identifies the bases within each cell. Conversely, identifying the bases within each block of $C(D)$ forces a congruence to be nonidentity because an open cell contains distinct points. Theorem~\ref{theorem:4.2} now gives $P_*=Q_\omega$.

For the second bound we prove $P_0\subseteq Q_1$ directly. In the proof of Lemma~\ref{lemma:3.1}, take the same $a,b\in T$, $h$, $U,V$ and crossing parameters. For $r_U\le d<z$ we have $\tau_U(d)>0$, so
\[
(K_a(\tau_U(d)),K_b(\tau_U(d)))\in U_{Q_0}.
\]
The last generating set in \eqref{eq:5} therefore puts $(z,V(d,\tau_U(d)))$ in $Q_1$. At $d=z$ use reflexivity. Interchanging $U,V$ gives the other side. The two neighborhoods and connectedness argument of Lemma~\ref{lemma:3.1} now give $P_0\subseteq Q_1$ without assuming that $Q_1$ extends to a congruence. Monotonicity yields $P_i\subseteq Q_{i+1}$, whence $P_*=P_n\subseteq Q_{n+1}\subseteq Q_\omega=P_*$.
\end{proof}

The bound for $Q_i$ uses the whole last open cell. It also applies to a smaller tail on which \eqref{eq:3} still holds, by choosing $a,b$ there. The cut update lemma itself requires neither \eqref{eq:3} nor continuity in the base.

\begin{corollary}[strong congruences]\label{corollary:4.5}
Under the hypotheses of Theorem~\ref{theorem:4.2}, equality is the only strong congruence exactly when $U_{Q_\omega}$ contains a pair with exactly one endpoint in~$B$.

\end{corollary}
\begin{proof}
Let $E_0$ be the least nonidentity weak congruence from Theorem~\ref{theorem:4.2}. A nonidentity strong congruence exists exactly when $E_0$ is strong. Indeed, $E_0$ is contained in every nonidentity strong congruence, and preservation of membership in $B$ passes to smaller congruences \cite[p. 20, Proposition~1.16(i)]{Burmeister}.

Define the equivalence $R$ on $X$ by $x\,R\,y$ if and only if $x\in B\Leftrightarrow y\in B$. By Theorem~\ref{theorem:4.1}, $E_0=\operatorname{EqCl}_X(U_{Q_\omega})$, since all generators lie in $J^2$ and points outside $J$ remain singletons. Thus $E_0\subseteq R$ if and only if $U_{Q_\omega}\subseteq R$. Negating this equivalence gives the stated criterion.
\end{proof}

\begin{proposition}[effective tests]\label{proposition:4.6}
Suppose that the graph of $K$ is given by a semialgebraic formula over the real algebraic numbers and that $\lambda$ and all specified cut points are real algebraic, given by exact representations.

(a) Under the height assumptions of Section~\ref{sec:1}, $F(C(S))$ is computable for any given finite set of cuts $S$.

(b) For a given finite $D$, the hypotheses of Corollary~\ref{corollary:4.4}(b) are decidable. When they hold, one can decide whether \eqref{eq:1} holds and whether equality is the only strong congruence.

\end{proposition}
\begin{proof}
We use effective quantifier elimination over the reals \cite[Section~2.1 of the arXiv version]{Basu}. Each algebraic parameter can be specified by an integer polynomial and a rational interval isolating the chosen real root. Write $G(b,t,u)$ for a quantifier-free formula defining the graph of $K$, obtained by elimination if needed.

For (a), let $\operatorname{Diff}_p(x,y)$ mean that $x-p$ and $y-p$ have different signs, counting zero separately. The condition $a\,C(S)\,b$ on bases is the finite conjunction of $\neg \operatorname{Diff}_s(a,b)$ over $s\in S$. By Lemma~\ref{lemma:4.3} a cut $p\in S$ is deleted exactly when there exist $a,b,d\in B$, $t>0$ and $u,v,w,z\in X$ satisfying
\[
\begin{gathered}
a\,C(S)\,b\ \land\ G(a,t,u)\ \land\ G(b,t,v)\\
{}\land G(d,u,w)\ \land\ G(d,v,z)\\
{}\land\bigl(\operatorname{Diff}_p(u,v)\lor \operatorname{Diff}_p(w,z)\bigr).
\end{gathered}
\]
Requiring the two outer evaluations even for a failure of the first comparison is harmless because $B$ is nonempty and $u,v\in J\subset X$. Test every $p\in S$ using the same set $S$ throughout the round. Deleting all failing cuts at once gives $S'$ without a search over chains.

For (b), first check that the input defines a function with the required domain and range, that $\lambda>1$ and that $D\subset B$. The remaining height assumptions and continuity on each specified open cell are first-order conditions. For instance, continuity in the base at fixed height quantifies first over the height and the point of the cell, then over the tolerance, and only then chooses a neighborhood. No uniform neighborhood is required. Condition \eqref{eq:3} is a first-order sentence with the two bases and the witnessing height chosen after the tolerance. Thus all hypotheses are decidable.

If the hypotheses hold, Corollary~\ref{corollary:4.4}(b) and (a) of this proposition give $Q_\omega=C(S_*)$ after at most $n=|D|$ rounds of cut tests. If $n=0$, take $S_*=\varnothing$ immediately. Since every surviving cut is a singleton block, \eqref{eq:1} holds exactly when $S_*=\varnothing$. By Corollary~\ref{corollary:4.5}, equality is the only strong congruence exactly when
\[
\exists a,b\in B\ \exists t>0\quad
a\,C(S_*)\,b\ \land\ K_a(t)\le\lambda<K_b(t).
\]
Symmetry permits this order of endpoints. Equality with $\lambda$ belongs on the outside of $B$. Substituting the graph formula for the two evaluations gives the last decision. The round bound counts updates and does not estimate the cost of quantifier elimination.
\end{proof}

\section{Sharpness of the bounds}\label{sec:5}

\subsection*{The countable bound}

\begin{theorem}\label{theorem:5.1}
There is a piecewise semialgebraic family defined over $\mathbb Q$ with one exceptional base for which the iteration in Theorem~\ref{theorem:4.2}, with $(M,\infty)=T$, first reaches its fixed point at stage $\omega$. In this example \eqref{eq:1} holds.

\end{theorem}
\begin{proof}
Let $\lambda=2$, $D=\{3\}$ and $T=(3,\infty)$. Put $\sigma(b)=\min\{b/4,3/4\}$ and define
\[
K_b(t)=
\begin{cases}
1+2t,&0<t\le\sigma(b),\\
1+2\sigma(b)+\dfrac{b-1-2\sigma(b)}{1-\sigma(b)}(t-\sigma(b)),
   &\sigma(b)<t\le1,\\
bt,&2<b\le3,\ t>1,\\
(b+1)t-1,&b>3,\ t>1.
\end{cases}
\]
The first two pieces join at height $\sigma(b)$ and the second ends at $(1,b)$. Its slope is $2(b-2)/(4-b)$ for $2<b\le3$ and $4(b-5/2)$ for $b>3$. Both are positive, and the remaining pieces have positive slopes and match at height $1$. Thus the height assumptions hold. For $t\le1$ the fixed-height function is continuous on all of $B$, including at the moving join. For $t>1$ it jumps at $3$ from $3t$ to the right limit $4t-1$. All sections in $T$ agree through height $3/4$, so \eqref{eq:3} fails.

Write $R_m=\Delta_B\cup(m,\infty)^2$. We prove the exact update
\begin{equation}\label{eq:7}
F(R_m)=R_c,\qquad c=1+m/2,\qquad 2<m\le3.
\end{equation}
In particular $2<c<m$. At height $m/4$ every base $b>m$ gives $c$, and at smaller heights all such bases agree as well. By strict increase, every nondiagonal pair in $U_{R_m}$ has both entries above $c$. The same holds for $H_{R_m}$ by finite chaining. Moreover, for $u>c$ and $d>2$,
\[
K_d(u)\ge du>2c=m+2>m.
\]
Thus the second test in \eqref{eq:4} adds no pairs outside $R_m$. Since $R_c$ is an equivalence, \eqref{eq:5} gives $F(R_m)\subseteq R_c$.

For the reverse inclusion let $I_t=\{K_b(t):b>m\}$ for $0<t\le1$. Each $I_t$ is an interval by continuity in the base, and $I_t^2\subseteq U_{R_m}$. We show that every $z>c$ is interior to some $I_t$. For $z>m$ use $I_1=(m,\infty)$.

If $m=3$, then $I_t=(1+2t,\infty)$ for $3/4<t\le1$, by the second branch. Taking $t$ sufficiently close to $3/4$ from above covers each $z>5/2$.

Now let $m<3$ and $c<z\le m$. Put $t_0=(z-1)/2$, so $m/4<t_0<1$. The second slope at base $m$ is strictly less than $2$, while $K_3(t)=1+2t$ through height $1$. Hence
\[
K_m(t_0)<1+2t_0=z=K_3(t_0).
\]
Choose $t$ slightly above $t_0$ with $t<1$ and $K_m(t)<z<K_3(t)$. By continuity in the base there is $b\in(m,3)$ with $K_b(t)<z$. Both $b$ and $3$ belong to $(m,\infty)$, so $z$ is interior to $I_t$.

It follows that the $H_{R_m}$-classes restricted to $(c,\infty)$ are relatively open. Connectedness gives a single class there, proving $R_c\subseteq F(R_m)$ and completing \eqref{eq:7}. Starting at $Q_0=R_3$ we obtain
\[
Q_i=R_{2+2^{-i}}\qquad(i=0,1,2,\ldots).
\]
Every inclusion $Q_i\subsetneq Q_{i+1}$ is strict. For any $x,y>2$ some $i$ satisfies $2+2^{-i}<\min\{x,y\}$, so $Q_\omega=B^2$. Theorem~\ref{theorem:4.2} proves \eqref{eq:1}.
\end{proof}

This is a lower bound for the specified iteration from $Q_0$, even with rational formulas and a single jump. It does not rule out a different finite decision procedure. Theorem~\ref{theorem:2.2} already gives \eqref{eq:1} here by continuity at heights below $1$.

\subsection*{The finite bounds}

\begin{theorem}\label{theorem:5.2}
For every $n\ge1$ there is a piecewise semialgebraic family defined over $\mathbb Q$ satisfying the hypotheses of Corollary~\ref{corollary:4.4}(b) for which the iteration from $P_0$ requires exactly $n$ strict updates and the iteration from $Q_0=\Delta_B\cup T^2$ requires exactly $n+1$. Both sequences end at $B^2$.

\end{theorem}
\begin{proof}
Take $\lambda=p_0=2$, $p_j=2+j$ for $1\le j\le n$, and $D=\{p_1,\ldots,p_n\}$. The construction first deletes the highest cut. Deleting a cut makes its base equivalent to the tail. At the next lower cut this newly available base has a different inverse height from the tail bases.

For $1\le j\le n$ set
\[
h_j(b)=\frac12+\frac{j}{2(n+1)}+\delta_j(b),\qquad
\delta_j(b)=
\begin{cases}
1/(4(n+1)),&j<n\text{ and }b=p_{j+1},\\
0,&\text{otherwise}.
\end{cases}
\]
For $0\le t\le1$ interpolate linearly through the following nodes in order:
\[
\begin{gathered}
(0,1),\quad (1/8,1+1/(4b)),\quad (1/4,3/2),\quad (1/2,2),\\
(h_j(b),p_j)\quad (1\le j\le n,\ p_j<b),\qquad (1,b).
\end{gathered}
\]
Include the intermediate cut nodes in increasing order of $j$ and only when $p_j<b$. Thus at a cut base $b=p_i$ the value $p_i$ first occurs at the final node. Each shift is half the spacing of the unshifted heights, and the largest possible node height before the final node is $1/2+n/(2(n+1))<1$. All heights and all values increase strictly. The first slope is $2/b$, giving \eqref{eq:3}.

For $t>1$ define
\[
K_b(t)=
\begin{cases}
b+(r(b)-b)(1-1/t),&2<b\le p_{n-1},\\
b+(p_n-b)(t-1)/(q(b)-1),&p_{n-1}<b<p_n,\\
b+t-1,&b\ge p_n,
\end{cases}
\]
where $r(b)$ is the least cut strictly above $b$ in the first case, and
\[
q(b)=3/2+(b-p_{n-1})/4\in(3/2,7/4)
\]
in the second. The first case is empty for $n=1$. These branches increase strictly from $b$. On each open base cell the list of nodes and their heights are fixed and the values vary continuously. The formulas above height $1$ are continuous there as well. All interpolations and branches use rational functions on finitely many semialgebraic pieces with nonzero denominators, so the graph is semialgebraic over $\mathbb Q$.

Write $S_k=\{p_1,\ldots,p_k\}$, with $S_0=\varnothing$. We claim
\begin{equation}\label{eq:8}
F(C(S_k))=C(S_{k-1})\qquad(1\le k\le n).
\end{equation}
Put $P=C(S_k)$. We exhibit two pairs in $U_P\cap B^2$ linking $p_k$ to both adjacent blocks. For $k=n$, choose $p_{n-1}<a<b<p_n$. At height $q(a)$ the outputs are $p_n$ and a point in $(p_{n-1},p_n)$. At $q(b)>q(a)$ they are a point above $p_n$ and $p_n$.

For $k<n$, take $a\in T$ and $b=p_{k+1}$. Both lie in the block $(p_k,\infty)$. At $h_k(a)$ the outputs are $p_k$ and a point in $(p_{k-1},p_k)$, since the section at $b$ has passed the previous cut node (or the node $(1/2,2)$ if $k=1$). At $h_k(b)>h_k(a)$ they are a point above $p_k$ and $p_k$. In either case these two pairs and $P$ give $C(S_{k-1})\subseteq F(P)$.

Fix $j<k$ with $j\ge1$. A base below $p_j$ stays strictly below $p_j$ at every height, since the first branch above height $1$ stays below the next cut. The base $p_j$ is a singleton. Above $p_j$ the only exceptional inverse height at level $p_j$ occurs at $p_{j+1}$, still a singleton because $j+1\le k$. Hence the first comparison preserves $p_j$. In the second comparison both inputs to $K_d$ exceed $1$. Both outputs are below $p_j$ for $d<p_j$ and above it for $d\ge p_j$. These sign agreements persist along finite chains, so \eqref{eq:5} gives $F(P)\subseteq C(S_{k-1})$. This proves \eqref{eq:8}, including $k=1$ when there are no lower cuts to test.

Finally, start with $Q_0=\Delta_B\cup T^2$. We prove $Q_1=P_0$. The proof of Corollary~\ref{corollary:4.4}(b) gives the inclusion $P_0\subseteq Q_1$. For the reverse, tail bases have identical inverse heights at every cut. Hence every pair in $U_{Q_0}$ agrees in sign at every cut, and this persists along chains. In the second comparison the lower cuts are preserved as above.

At $p_n$, bases $d\le p_{n-1}$ stay strictly below $r(d)\le p_n$ at finite heights above $1$, while bases $d\ge p_n$ send all such heights above $p_n$. Only $p_{n-1}<d<p_n$ remains. Here $K_d$ reaches $p_n$ at $q(d)\in(3/2,7/4)$. All tail sections traverse this range along $K_b(t)=1+2t$ on $[1/4,1/2]$. Their unique inverse height at $q(d)$ is $(q(d)-1)/2$, independent of $b$, so their values at any fixed height agree in sign relative to $q(d)$. Applying $K_d$ therefore preserves the sign relative to $p_n$. This verifies $Q_1\subseteq P_0$ by \eqref{eq:5}.

The first tail update is strict because distinct points in $(2,p_1)$ are unrelated in $Q_0$ and equivalent in $P_0$. Equation \eqref{eq:8} now gives
\[
Q_{i+1}=P_i=C(S_{n-i})\qquad(0\le i\le n).
\]
Each deletion strictly enlarges the relation. For $n=1$ the shifted nodes and the first branch above height $1$ are absent, and the same argument gives $Q_0\subsetneq Q_1=P_0\subsetneq Q_2=B^2$.
\end{proof}

\section{A jump with distinct germs}\label{sec:6}

Let $\lambda=2$ and take $D=\{3\}$. Use
\[
K_b(t)=
\begin{cases}
1+(b-1)t,&2<b<3,\ 0<t\le1,\\
b+(3-b)(t-1)/2,&2<b<3,\ t>1,\\
1+2t,&b=3,\\
1+2(2t)^b,&b>3,\ 0<t\le1/2,\\
3+(2t-1)(b-3),&b>3,\ t>1/2 .
\end{cases}
\]
All joins match, all sections in height are strictly increasing, and the normalizations hold. The linear germs have distinct slopes and the other germs have distinct exponents.

Consider the classes $(1,3),\{3\},(3,\infty)$ and singletons on $(0,1]$. At a fixed height the bases in $(2,3)$ yield values below, equal to, or above 3 according as the height is below, equal to, or above 3. For bases above 3 the corresponding threshold is $1/2$. At base 3 it is 1. Each of these three thresholds is a singleton height class. All outputs exceed 1. This verifies compatibility in both positions.

This is the least nonidentity weak congruence. Indeed, for $0<t\le1$ the image of $(2,3)$ is $(1+t,1+2t)$. These intervals cover $(1,3)$, and each lies in one $H_{P_0}$-class. Connectedness puts the whole union in one class. The interval $(3,\infty)$ is already a block of $P_0$. Compatibility of the displayed relation excludes any further identifications in $H_{P_0}$. Its restriction is $P_0$, so Theorem~\ref{theorem:4.1} gives $F(P_0)=P_0$ and Corollary~\ref{corollary:4.4} gives $Q_\omega=P_0$. Thus the three base cells remain distinct. The outputs at height $3/4$ from bases in $(2,3)$ range over $(7/4,5/2)$, giving a generating pair across $2$. Corollary~\ref{corollary:4.5} therefore shows that equality is the only strong congruence.

\section{Questions}\label{sec:7}

Theorem~\ref{theorem:5.1} rules out finite stabilization in general when the last open cell has a common initial interval of agreement. Which further conditions on the family ensure finite stabilization from $\Delta_B\cup T^2$ in this case?

The sign test \eqref{eq:6} handles every partition $C(S)$. For a semialgebraic family over the real algebraic numbers, can one decide \eqref{eq:4} for arbitrary partitions into unions of cells with real algebraic endpoints, including blocks made of separated intervals?

\section*{AI use}

OpenAI ChatGPT (GPT-6.3 Astra), including Codex, was used to develop and check the arguments and examples, draft and revise the manuscript, and prepare and check the LaTeX source and PDF. Anthropic Claude Opus 5.6 provided AI review, proposed the weaker hypothesis \eqref{eq:3} and the countable iteration in Theorem~\ref{theorem:4.2}, supplied proofs of both refinements, suggested the minimality argument in Section~\ref{sec:6}, proposed the counterexample and proof underlying Theorem~\ref{theorem:5.1}, and supplied the one-update inclusion $P_0\subseteq Q_1$ and the refinement of Theorem~\ref{theorem:2.2}. Claude also suggested the generator criterion in Corollary~\ref{corollary:4.5} and the additional decisions in Proposition~\ref{proposition:4.6}(b).

ChatGPT with Codex developed the shorter proof of Corollary~\ref{corollary:4.5} using equivalence closure. Claude recommended including this proof in the manuscript. ChatGPT with Codex independently checked Lemma~\ref{lemma:3.1} and Theorem~\ref{theorem:4.2}, developed the inverse-height proof of Lemma~\ref{lemma:3.1} and revised the interval argument in Theorem~\ref{theorem:5.1}. ChatGPT with Codex also developed Lemma~\ref{lemma:4.3}, the resulting effective test, the improved finite bounds and the construction proving their sharpness in Theorem~\ref{theorem:5.2}. ChatGPT with Codex rechecked Corollary~\ref{corollary:4.5} and Proposition~\ref{proposition:4.6} and incorporated a direct proof of \eqref{eq:8} following a suggestion from Claude. The construction was also checked on finite samples using exact rational arithmetic.

\end{document}